\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Uniform small points for rational maps on the projective line via higher abc},
  pdfauthor={Yutong Zhang and Yaoran Yang}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{inputthm}{Higher \(abc\) input}
\newcommand{\Q}{\mathbb Q}

\newcommand{\PL}{\mathbb P^1}
\newcommand{\E}{\mathbb E}
\newcommand{\hhat}{\widehat h}
\newcommand{\HH}{\mathcal H}
\newcommand{\MM}{\mathcal M}
\newcommand{\GG}{\mathrm{PGL}_2}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Ram}{\operatorname{Ram}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Col}{\operatorname{Col}}
\newcommand{\Pre}{\operatorname{PrePer}}
\newcommand{\Norm}{\mathrm N}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\nn}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\numberwithin{equation}{section}
\title[Uniform small points on the projective line]{Uniform small points
for rational maps on the projective line via higher $abc$}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 13, 2026}

\begin{document}
\begin{abstract}
Let \(f\) be a rational map of degree \(d\ge2\) over a number field
\(K\) of degree at most \(D\), and let \(\HH_K(f)\) be one plus the
minimum coefficient height in its \(\GG(K)\)-conjugacy class.
Assuming the bounded-degree higher \(abc\) inequality, we prove that
\(\hhat_f(x)\le\delta\HH_K(f)\) holds for at most \(M\) points
\(x\in\PL(K)\), where \(\delta>0\) and \(M\) depend only on
\(d\) and \(D\). This gives the Morton--Silverman uniform boundedness
conjecture on \(\PL\) and Silverman's dynamical Lang inequality.
For each integer \(k\ge1\) and each finite set of at least
\(m_0(k,D)\) points in \(\PL(K)\), we bound the mean cross-ratio height
in terms of the frequency of pairwise collisions outside a finite set of primes. The contribution from the
excluded primes and ramification has coefficient \(8/k\).
We obtain this factor by taking \(k\) cross-ratios with three common
reference points. A determinant of homogeneous iterates bounds the
collision sum at primes of good reduction. Interpolation bounds
\(\HH_K(f)\) in terms of the mean cross-ratio height of
\(S\cup f(S)\) for finite \(S\subset\PL(K)\) with \(\#S\ge2d+1\).
\end{abstract}
\maketitle

\section{The two uniformity problems}

Let \(K\) be a number field and \(f\in K(z)\) a rational map of degree
\(d\ge2\). Write \(h\) for absolute logarithmic projective height and
\(h(f)\) for the height of the joint coefficient vector of a coprime
homogeneous lift of \(f\). Put
\begin{equation}\label{scales}
 \HH_K(f)=1+\min_{\gamma\in\GG(K)} h(\gamma f\gamma^{-1}),
 \qquad
 \hhat_f(x)=\lim_{j\to\infty}d^{-j}h(f^j(x)).
\end{equation}
The minimum exists by Northcott's theorem. A point is \emph{preperiodic}
if its forward orbit is finite, and \emph{wandering} otherwise.
The minimum may vary among \(K\)-forms of a given geometric conjugacy
class, but it need not distinguish them. For instance, \(z^3\) and
\(-z^3\) both have coefficient height zero and are conjugate over
\(\Q(i)\). They have four and two \(\Q\)-rational fixed points,
respectively, so they are not conjugate over \(\Q\).

\begin{theorem}\label{main}
Assume the higher \(abc\) inequality of Section~\ref{sec:input}.
For integers \(d\ge2\) and \(D\ge1\) there exist \(\delta=\delta(d,D)>0\)
and an integer \(M=M(d,D)\ge1\) such that for every number field \(K\)
with \([K:\Q]\le D\) and every \(f\in K(z)\) of degree \(d\),
\begin{equation}\label{small}
 \#\{x\in\PL(K) : \hhat_f(x)\le\delta\,\HH_K(f)\}\le M .
\end{equation}
\end{theorem}

\begin{corollary}\label{both}
With the hypotheses and constants of Theorem~\ref{main}, write
\(\Pre(f,K)\) for the set of \(K\)-rational preperiodic points of \(f\).
Then
\begin{align}
 \#\Pre(f,K)&\le M, \label{ubc}\\
 \hhat_f(x)&>\delta d^{-M}\HH_K(f)
       \qquad\text{for every wandering } x\in\PL(K). \label{lang}
\end{align}
\end{corollary}
\begin{proof}
Each preperiodic point has canonical height zero. If \eqref{lang}
fails, then \(x,f(x),\ldots,f^M(x)\) give \(M+1\) distinct points in
the set in \eqref{small}, since \(\hhat_f(f(x))=d\hhat_f(x)\).
\end{proof}

Equation~\eqref{ubc} is the projective-line case of the conjecture of
Morton and Silverman \cite{MS}. Equation~\eqref{lang} gives the minimal
coefficient height formulation of Silverman's dynamical Lang conjecture
\cite[Conjecture 22]{AWS}, uniformly over number fields of degree
at most \(D\).
Section~\ref{sec:consequences} treats the moduli and minimal resultant
formulations \cite[Conjecture 4.98]{Silverman} and
\cite[Conjecture 3.17]{Zhang}. Hutz \cite[Conjectures 1 and 2]{Hutz}
records both conjectures for rational maps on \(\PL\).

Assuming a generalized \(abc\) conjecture, Looper
\cite[Theorems 1.2 and 1.3]{Looper} proves uniform boundedness for
polynomials over a fixed number field and bounds the canonical height
of wandering points from below in terms of the critical height.
Our use of cross-ratios follows Looper, who credits Benedetto with
this suggestion. For general rational maps,
Yap \cite[Theorems 1.1 and 1.2]{Yap} proves bounds that depend on the
number of places of bad reduction, counting all archimedean places
as bad. We use Baker's basis of homogeneous forms
\cite[Proposition 2.6]{Baker} to bound the frequency of collisions at
finite places of good reduction.

For a model of minimum coefficient height, the sum of the normalized
logarithms of the norms of the bad primes is \(O_d(\HH_K(f))\).
To reduce the coefficient of this term, we form a single zero-sum
tuple from \(k\) cross-ratios with three common reference points.
For a finite set \(T\) with mean cross-ratio height \(\rho(T)\),
the sampling in Lemma~\ref{shared} gives an expected tuple height
of at least \(k\rho(T)/2\), whereas each
bad prime contributes at most once to its radical. Proposition~\ref{config}
applies to all sufficiently large finite sets, independently of the
dynamics.
Interpolation bounds \(\HH_K(f)\) from above in terms of
\(\rho(S\cup f(S))\) for any finite \(S\subset\PL(K)\) with
\(\#S\ge 2d+1\).

\section{Heights and the arithmetic input}\label{sec:input}

For a number field \(E\) put \(e_E=[E:\Q]\).
At a finite place \(v\), write \(q_v=\#\kappa(v)\),
\(\ell_v=\log q_v/e_E\), and \(|x|_v=q_v^{-\ord_v(x)}\) with integral
valuation. At an infinite place use the ordinary absolute value with
weight \(n_v=1\) or \(2\) according as the place is real or complex.
Set \(n_v=1\) at finite places. For a nonzero vector \(a\) over \(E\),
\[
 h([a])=\frac1{e_E}\sum_v n_v\log\nn{a}_v,
 \qquad \nn{a}_v=\max_i|a_i|_v.
\]
In particular \(h(z)=h([z:1])=(2e_E)^{-1}\sum_v n_v
\big|\log |z|_v\big|\) for \(z\ne0\), by the product formula.

For a tuple \(a\) of nonzero elements and a finite set \(B\) of finite
places, define
\begin{align*}
 \rad_E(a)&=\sum_{\substack{v\text{ finite}\\
       \ord_v(a_i)\text{ not all equal}}}\ell_v,
 & \wt_E(B)&=\sum_{v\in B}\ell_v,\\
 \Ram(E)&=\sum_{v\text{ finite}}(e_v-1)\ell_v,
 &R_E(B)&=\wt_E(B)+\Ram(E),
\end{align*}
where \(e_v\) is the ramification index over \(\Q\).
We use the following bounded-degree specialization of the higher
\(abc\) inequality in \cite{OAI}.

\begin{inputthm}
For integers \(n\ge2\) and \(D\ge1\) there are a nonzero homogeneous polynomial
\(P\in\Q[A_1,\ldots,A_n]\) and a constant \(C_{n,D}\) with the
following property. For every number field \(E\) of degree at most \(D\)
and every \(a\in(E^\times)^{n+1}\) with
\(\sum_{i=1}^{n+1}a_i=0\) and \(P(a_1,\ldots,a_n)\ne0\),
\begin{equation}\label{abc}
 h([a])\le 2\big(\rad_E(a)+\Ram(E)\big)+C_{n,D}.
\end{equation}
\end{inputthm}

To obtain \eqref{abc} from \texttt{SharpHigherABC} in \cite{OAI}, take
\(F=\Q\), \(b=D\) and \(\varepsilon=u=1\). The field generated over
\(\Q\) by the coordinate ratios is a subfield of \(E\), so its degree
is at most \(D\). The base-field factor is \(1\) and the relative
ramification term is \(\Ram(E)\).
Sutherland \cite{MIT} reports independent checks of the Lean proof
of \texttt{SharpHigherABC} against its formal statement.

\begin{lemma}\label{ram}
Let \(L\ge0\). Suppose \(E\) has degree at most \(D\) and is generated over \(\Q\) by
a finite collection of algebraic numbers of height at most \(L\).
Then \(\Ram(E)\ll_D 1+L\), independently of the size of the collection.
\end{lemma}
\begin{proof}
Adjoin generators one at a time, omitting redundant ones. Each strict
step at least doubles the degree, so at most \(\lfloor\log_2D\rfloor\)
generators suffice. For such a generator \(\alpha\) of degree \(r\),
let \(A\in\mathbb Z[t]\) be its primitive minimal polynomial, with
leading coefficient \(a_r\). Its coefficients are bounded by
\(2^r\exp(rh(\alpha))\) by the product formula for the Mahler measure.
Consequently \(\log|a_r\operatorname{disc}(A)|\ll_D 1+L\).
Outside the primes dividing this nonzero integer the polynomial becomes
monic after division by a unit and has separable reduction. Its local
splitting field is unramified by Hensel's lemma. Composita preserve this
property. Above any rational prime \(p\) the total contribution to
\(\Ram(E)\) is at most \(\log p\), since
\(\sum_{v\mid p} e_v[\kappa(v):\mathbb F_p]=e_E\). Summing proves the claim.
\end{proof}

\section{A cross-ratio bound for finite sets}\label{sec:cross}

Let \(T\subset\PL(E)\) be a set of \(m\ge4\) points. Write \([x,y]\)
for the determinant of two homogeneous coordinate vectors. For distinct
\(a,b,c\) the map
\[
 \tau_{a,b,c}(x)=\frac{[x,b][a,c]}{[x,c][a,b]}
\]
sends \(a,b,c\) to \(1,0,\infty\), respectively. Define
\begin{align}
 \rho(T)&=\E_{a,b,c,x}\,h\big(\tau_{a,b,c}(x)\big),\label{rho}\\
 \Col_{E,B}(T)&=\sum_{\substack{v\ \mathrm{finite}\\v\notin B}}
       \ell_v\,\Pr_{x,y}(\widetilde x_v=\widetilde y_v).\label{collision}
\end{align}
The two averages use uniform ordered tuples of distinct elements of \(T\).
The point \(\widetilde x_v\in\PL(\kappa(v))\) is obtained by reducing
a primitive local lift of \(x\). Definition~\eqref{collision} also
applies when \(m=2,3\).
Only finitely many primes contribute, as each pair is distinct.
The quantity \(\rho\) is invariant under simultaneous projective changes
of coordinates. The collision sum uses the chosen coordinates.

\begin{proposition}\label{config}
Assume \eqref{abc}. For integers \(k\ge1\) and \(D\ge1\) there are
\(m_0(k,D)\) and \(C(k,D)\) such that if \([E:\Q]\le D\) and
\(m\ge m_0(k,D)\), then for every finite set \(B\) of finite places,
\begin{equation}\label{upper}
 \rho(T)\le \frac{8}{k}R_E(B)+48\,\Col_{E,B}(T)+C(k,D).
\end{equation}
\end{proposition}

In \eqref{upper} the coefficient of \(R_E(B)\) tends to zero as \(k\)
increases, while the coefficient of the collision sum stays fixed.
The factor \(k\) in the next inequality comes from using the same
reference triple for all \(k\) cross-ratios.

\begin{lemma}\label{shared}
Choose \(a,b,c\) uniformly without replacement from \(T\). Given this
triple, draw \(x_1,\ldots,x_k\) independently and uniformly from
\(T\setminus\{a,b,c\}\), allowing repetitions. Set \(z_i=\tau_{a,b,c}(x_i)\).
Then
\begin{equation}\label{amplify}
 \E\,h(z_1\cdots z_k)\ge \frac{k}{2}\rho(T).
\end{equation}
\end{lemma}

\begin{proof}
Fix \(b,c\) and a place \(v\). On \(U=T\setminus\{b,c\}\) put
\(u(y)=\log|[y,b]/[y,c]|_v\), using fixed lifts of \(b,c\). For
\(s=|U|\) let \(\bar u=s^{-1}\sum_{y\in U}u(y)\).
We have \(\log|z_i|_v=u(x_i)-u(a)\). Since \(x_i\) is uniform on
\(U\setminus\{a\}\),
\[
 \E(\log|z_i|_v\mid a,b,c)
  =\frac{s\bar u-u(a)}{s-1}-u(a)
  =\frac{s}{s-1}(\bar u-u(a)).
\]
Convexity of the absolute value gives
\[
 \E\left(\left|\sum_{i=1}^k\log|z_i|_v\right|\,\middle|\, a,b,c\right)
 \ge \frac{ks}{s-1}|u(a)-\bar u|.
\]
On the other hand, averaging the triangle inequality about \(\bar u\)
over ordered distinct pairs in \(U\) yields
\[
 \E\big(\big|\log|z_1|_v\big|\mid b,c\big)
 \le 2\,\E\big(|u(a)-\bar u|\mid b,c\big).
\]
Average the first bound over \(a\) and combine the two inequalities.
Now average over \(b,c\) and sum over places with weights \(n_v/(2e_E)\).
The product formula gives \eqref{amplify}.
\end{proof}

\begin{lemma}\label{exception}
With the preceding sampling rule, let \(Q\in\Q[Z_1,\ldots,Z_k]\)
be nonzero and let \(\mathcal B\) be the event \(Q(z_1,\ldots,z_k)=0\).
Then for each \(i\)
\[
 \E\big(\mathbf 1_{\mathcal B}h(z_i)\big)
 \le C_Q+\frac{\deg Q}{m-3}\rho(T)
\]
for a constant \(C_Q\) depending only on \(Q\).
\end{lemma}
\begin{proof}
View \(Q\) as a polynomial in the other variables with coefficients
in \(\Q[Z_i]\). There are only finitely many \(t\in\overline{\Q}\)
at which every coefficient vanishes, since at least one coefficient
is a nonzero polynomial in one variable. Let \(C_Q\) be the maximum
of zero and the heights of all such roots over all indices \(i\).
For any other value of \(z_i\), condition on \(a,b,c\) and \(z_i\).
The remaining variables are independent uniform draws from a set
of size \(m-3\),
since \(\tau_{a,b,c}\) is injective. A nonzero polynomial of total
degree \(r\) on such a product grid vanishes with probability at most
\(r/(m-3)\). This follows by induction on the number of variables,
first excluding zeros of the leading coefficient in the last variable
and then using the univariate root bound. The case of no remaining
variables is immediate. Multiply the conditional bound by \(h(z_i)\)
and average, using \(\E h(z_i)=\rho(T)\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{config}]
With the sampling of Lemma~\ref{shared}, put \(p_0=1\) and
\(p_i=z_1\cdots z_i\).
Consider the \(k+2\) nonzero entries
\begin{equation}\label{telescope}
 A=(p_0-p_1,\ p_1-p_2,\ \ldots,\ p_{k-1}-p_k,\ p_k,\ -1).
\end{equation}
They sum to zero and \(h([A])\ge h(p_k)\) by the last two entries.
For example, when \(k=2\) the tuple is
\((1-z_1,z_1(1-z_2),z_1z_2,-1)\).

Take \(n=k+1\) in \eqref{abc}. The polynomial
\(Q(Z)=P(A_1(Z),\ldots,A_{k+1}(Z))\) is nonzero, where \(A(Z)\)
is given by \eqref{telescope} with indeterminates \(Z_i\) in place of
the sampled values \(z_i\). Indeed, on \(\sum_{j=1}^{k+1} A_j=1\) put
\(p_i=1-\sum_{j=1}^i A_j\) for \(1\le i\le k\). On the dense open
subset where \(p_1\cdots p_k\ne0\), the inverse is \(Z_i=p_i/p_{i-1}\).
A homogeneous polynomial vanishing identically on this affine hyperplane
would vanish on the open set \(\sum A_j\ne0\) by scaling.

On the exceptional event \(\mathcal B\) of Lemma~\ref{exception}, we use
\(h(p_k)\le\sum_i h(z_i)\). By Lemmas~\ref{shared} and~\ref{exception}, for
\(m-3\ge4\deg Q\),
\begin{equation}\label{retained}
 \E\big(\mathbf 1_{\mathcal B^c}h([A])\big)
 \ge \frac{k}{2}\rho(T)-kC_Q-\frac{k\deg Q}{m-3}\rho(T)
 \ge \frac{k}{4}\rho(T)-kC_Q .
\end{equation}

If \(a,b,c,x_i\) have pairwise distinct reductions, \(z_i\) and
\(1-z_i\) are units. This follows from the formula for \(\tau\) and
the identity \(1-z_i=[x_i,a][c,b]/([x_i,c][a,b])\). If this holds
for every \(i\), all entries of \eqref{telescope} are units.
Outside \(B\), a prime in the radical therefore gives a collision
either among \(a,b,c\) or between some \(x_i\) and one of \(a,b,c\).
There are \(3+3k\le6k\) such pairs. Each is uniformly distributed
over ordered pairs of distinct points of \(T\). Hence
\begin{equation}\label{radical}
 \E\,\rad_E(A)\le\wt_E(B)+6k\,\Col_{E,B}(T).
\end{equation}
Apply \eqref{abc} off \(\mathcal B\), taking its additive constant
nonnegative. By \eqref{retained} and \eqref{radical},
\[
 \frac{k}{4}\rho(T)\le
  2R_E(B)+12k\,\Col_{E,B}(T)+C_{k+1,D}+kC_Q.
\]
Division by \(k/4\) proves \eqref{upper}, with \(m_0=3+\max\{1,4\deg Q\}\)
and \(C(k,D)=4C_Q+4C_{k+1,D}/k\).
\end{proof}

\section{Dynamics at the good primes}\label{sec:good}

Take \(g=[F_0:F_1]\) of degree \(d\ge2\) over \(E\), with coprime binary
forms of degree \(d\). Write \(F=(F_0,F_1)\),
\(H=1+h(g)\) and \(L_v=\nn{F}_v\) for the maximum absolute value of
their coefficients at \(v\). The model has good reduction at a
finite place \(v\) if its resultant is a unit after scaling the lift
locally so that \(L_v=1\). Denote the set of finite places of bad
reduction for this model by \(B_g\).

\begin{lemma}\label{model}
We have
\begin{equation}\label{modelbds}
 \wt_E(B_g)\le 2d\,h(g)+\log((2d)!),
 \qquad |h(x)-\hhat_g(x)|\ll_d H .
\end{equation}
The second bound holds for all \(x\in\PL(E)\).
\end{lemma}
\begin{proof}
Put \(R=\Res(F_0,F_1)\ne0\). At each finite place put
\(b_v=\min_{c\ne0}\ord_v(c)\), where \(c\) runs over the nonzero
coefficients of \(F\). The valuation of the resultant of a primitive
local lift is \(r_v=\ord_v(R)-2db_v\). Thus \(r_v\ge0\), with
\(r_v>0\) precisely on \(B_g\), and
\[
 r_v\log q_v=2d\log L_v-\log|R|_v .
\]
At each archimedean place the Sylvester determinant gives
\(|R|_v\le (2d)!\,L_v^{2d}\). The product formula for \(R\) yields
\[
 \wt_E(B_g)\le\sum_{v\ {\rm finite}}r_v\ell_v
 \le 2d\,h(g)+\log((2d)!).
\]

For the second estimate, \(h(g(x))\le d h(x)+h(g)+\log(d+1)\) follows
by evaluation. The adjugate of the same Sylvester matrix gives identities
\[
 R X_i^{2d-1}=U_{i0}F_0+U_{i1}F_1\qquad(i=0,1),
\]
where \(U_{ij}\) have degree \(d-1\) in the variables and coefficients
given up to sign by minors of size \(2d-1\). For a lift \(X\) of
\(x\), choose \(i\) with \(|X_i|_v=\nn{X}_v\). Each \(U_{ij}\) has at
most \(d\) terms, so
\[
 |R|_v\nn{X}_v^d\le c_v L_v^{2d-1}\nn{F(X)}_v,
 \qquad
 c_v=\begin{cases}1&v\text{ finite},\\ (2d)!&v\mid\infty.\end{cases}
\]
Summing logarithms and using the product formula gives
\(d h(x)\le h(g(x))+(2d-1)h(g)+\log((2d)!)\).
The bound for \(\hhat_g\), as well as existence of the limit in
\eqref{scales}, follows on telescoping the differences between
successive \(d^{-j}h(g^j(x))\).
\end{proof}

\begin{proposition}\label{det}
For any \(T\subset\PL(E)\) of size \(m\ge d\) one has
\begin{equation}\label{detest}
 \Col_{E,B_g}(T)
 \le 2\,\frac{1}{m}\sum_{x\in T}\hhat_g(x)
       +O_d\left(\frac{\log(2m)}{m}H\right).
\end{equation}
\end{proposition}

\begin{proof}
First take \(N=d^r\) distinct points \(x_1,\ldots,x_N\) with \(r\ge1\).
Choose lifts \(X_i\in E^2\setminus\{0\}\). Write \(F^{(j)}\) for the
\(j\)-th homogeneous iterate, starting with the identity. Following
Baker's basis construction \cite[Proposition 2.6]{Baker}, use the \(N\)
forms
\begin{equation}\label{basis}
 B_{\mathbf a}(X)=\prod_{j=0}^{r-1}
       F^{(j)}_0(X)^{a_j}F^{(j)}_1(X)^{d-1-a_j},
 \qquad 0\le a_j<d .
\end{equation}
Each form has degree \(N-1\). They form a basis of the binary forms of
this degree. In fact, on the affine chart, divide them all by the
nonzero product \(\prod_{j<r} F^{(j)}_1(t,1)^{d-1}\).
The resulting functions \(\prod_{j<r} g^j(t)^{a_j}\) form a basis of
\(E(t)\) over \(E(g^r(t))\). Indeed, \(g^j(t)\) is transcendental
over \(E\), and
\[
 [E(g^j(t)):E(g^{j+1}(t))]=[E(t):E(g(t))]=\deg g=d.
\]
Multiplying the power bases in this tower proves the assertion.
In particular the forms are independent over \(E\).

Let \(\Delta=\det(B_{\mathbf a}(X_i))_{i,\mathbf a}\).
Changing from monomials to \eqref{basis} expresses \(\Delta\), up to
sign, as a nonzero coefficient determinant times
\(\prod_{i<j}[X_i,X_j]\). In particular \(\Delta\ne0\).
At a finite place define the nonnegative quantity
\[
 \lambda_v(x_i,x_j)=
 \log\frac{\nn{X_i}_v\nn{X_j}_v}{|[X_i,X_j]|_v}.
\]
It is at least \(\log q_v\) when the reductions coincide.
For each place put
\[
 W_v=(d-1)\sum_{i=1}^N\sum_{j=0}^{r-1}
                       \log\nn{F^{(j)}(X_i)}_v.
\]
We claim that
\begin{equation}\label{localdet}
 \log|\Delta|_v\le
 \begin{cases}
 W_v-\displaystyle\sum_{i<j}\lambda_v(x_i,x_j),&v\text{ finite and good},\\
 W_v,&v\in B_g,\\
 W_v+\log(N!),&v\mid\infty .
 \end{cases}
\end{equation}
The last two estimates follow by expanding the determinant row by row.
For the first, replacing \(F\) by \(\alpha F\) multiplies \(F^{(j)}\)
by \(\alpha^{(d^j-1)/(d-1)}\). Thus both \(\log|\Delta|_v\) and
\(W_v\) change by
\[
 N\sum_{j=0}^{r-1}(d^j-1)\log|\alpha|_v .
\]
We may therefore take \(F\) primitive and integral at \(v\).
The coefficient determinant of \eqref{basis} is then integral.
Good reduction
implies \(\nn{F(Y)}_v=\nn{Y}_v^d\) for every \(Y\), by first taking
\(Y\) primitive and using the unit resultant. Hence
\(W_v=(N-1)\sum_i\log\nn{X_i}_v\). The Vandermonde product above now
gives the first line of \eqref{localdet}.

Sum \eqref{localdet} with the normalized weights and use the product
formula for \(\Delta\). With \(T_N=\{x_1,\ldots,x_N\}\) this gives
\begin{align*}
 \binom N2\Col_{E,B_g}(T_N)
 &\le\log(N!)+(d-1)\sum_{i=1}^N\sum_{j=0}^{r-1} h(g^j(x_i))\\
 &\le (N-1)\sum_{i=1}^N\hhat_g(x_i)+O_d(N\log(2N)H),
\end{align*}
where we used Lemma~\ref{model} and \((d-1)\sum_{j<r}d^j=N-1\).
Divide by \(\binom N2\). For arbitrary \(m\), choose \(N\le m<dN\)
with \(N\) a power of \(d\) and average over uniform \(N\)-element
subsets of \(T\). The averages over single points and over distinct
pairs become the corresponding averages on \(T\). Since
\(\log(2N)/N\le d\log(2m)/m\), this gives \eqref{detest}.
\end{proof}

\section{Recovering the height of the map}\label{sec:interpolation}

\begin{lemma}\label{interpol}
Let \(S\subset\PL(K)\) have \(s\ge 2d+1\) elements and
\(T=S\cup f(S)\). Then
\begin{equation}\label{lower}
 \HH_K(f)\le 4d(2d+1)\rho(T)+1+\log((2d+1)!).
\end{equation}
\end{lemma}
\begin{proof}
Fix three distinct points \(a,b,c\) of \(T\), take
\(\tau=\tau_{a,b,c}\) and write \(g=\tau f\tau^{-1}\).
Any \(r=2d+1\) distinct points \(x_i\in S\) determine \(g\) from the
pairs \(y_i=\tau x_i,\ w_i=\tau f(x_i)\). Indeed the equations
\([G(y_i),w_i]=0\) are linear in the \(2d+2\) coefficients of the
unknown pair \(G\) of degree-\(d\) forms. For any solution, the
cross-product with a coprime lift of \(g\) is a binary form of
degree \(2d\) vanishing at all \(y_i\), even if \(G(y_i)=0\) for
some \(i\). The \(y_i\) are distinct, so the form vanishes identically.
Coprimality and equality of degrees imply that \(G\) is a scalar
multiple of the lift.

The matrix has a one-dimensional kernel and hence rank \(r\).
Its signed maximal minors give a coefficient vector for \(g\).
The row indexed by \(i\) has norm at most
\(\nn{y_i}_v^d\nn{w_i}_v\) in homogeneous coordinates. Hence
\[
 h(g)\le \log(r!)+\sum_{i=1}^r\big(d h(\tau x_i)+h(\tau f(x_i))\big).
\]
Average over \(r\)-element subsets of \(S\). Each value of \(f\)
has at most \(d\) distinct preimages and \(m=|T|\le2s\), so
\[
 \HH_K(f)-1\le h(g)\le
 \log(r!)+\frac{2dr}{s}\sum_{y\in T}h(\tau y)
 \le\log(r!)+\frac{4dr}{m}\sum_{y\in T}h(\tau y).
\]
The three reference points have images of height zero. Averaging the
last expression over triples replaces the mean height by
\((m-3)\rho(T)/m\), proving \eqref{lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose \(\gamma\in\GG(K)\) such that \(g=\gamma f\gamma^{-1}\)
satisfies \(H=1+h(g)=\HH_K(f)=\HH_K(g)\). Since
\(g^j(\gamma x)=\gamma f^j(x)\) and \(h(\gamma y)=h(y)+O_\gamma(1)\),
dividing by \(d^j\) and taking the limit gives
\(\hhat_g(\gamma x)=\hhat_f(x)\).

Let \(S\subset\PL(K)\) consist of \(s\ge2d+1\) distinct points with
\(\hhat_g(x)\le\delta H\), where \(0<\delta\le1\) will be chosen below.
Put \(T=S\cup g(S)\), \(m=|T|\). Every \(y\in T\) satisfies
\(\hhat_g(y)\le d\delta H\), so \(h(y)\ll_d H\) by Lemma~\ref{model}.
Let \(E\subseteq K\) be generated by the finite affine coordinates
of \(T\) and the coefficient ratios of \(g\) with respect to one nonzero
coefficient. Projecting the coefficient vector onto two coordinates
shows that each ratio has height at most \(h(g)\). Thus \(g\) and \(T\)
are defined over \(E\). Since \(g\) attains the minimum over
\(\GG(K)\) and \(\GG(E)\subseteq\GG(K)\), we have \(\HH_E(g)=H\).
Lemmas~\ref{ram} and~\ref{model} give
\begin{equation}\label{cost}
 R_E(B_g)\le A_{d,D} H .
\end{equation}
Using \(E\) in \eqref{cost} keeps the bound independent of the
ramification of \(K/E\).

Put \(L_d=4d(2d+1)\). For \(m\ge m_0(k,D)\), combine
\eqref{lower}, \eqref{upper}, \eqref{cost} and \eqref{detest} to obtain
\begin{equation}\label{absorb}
 H\le\left(\frac{8L_d A_{d,D}}{k}
       +96dL_d\delta+B_d\frac{\log(2m)}m\right)H+C_{d,D,k}.
\end{equation}
Here \(B_d\) is independent of \(k,D,\delta\). First choose \(k\) large
enough that the first term in parentheses is at most \(1/6\).
Next choose \(\delta>0\) making the second term at most \(1/6\).
Finally choose \(m_1\ge\max\{2d+1,m_0(k,D)\}\) making the third
term at most \(1/6\) for all \(m\ge m_1\).

Sets of size \(s<2d+1\) already satisfy \(s<m_1\), as do sets
with \(m<m_1\). Otherwise the coefficient of \(H\) on the right
of \eqref{absorb} is at most \(1/2\). Hence
\(H\le 2C_{d,D,k}\), so the points of \(S\) have bounded ordinary height
depending only on \(d,D\). Their degrees over \(\Q\) are at most \(D\).
Northcott's theorem gives a uniform bound on their total number, over
all such fields at once. Since \(S\) was arbitrary, this proves
\eqref{small}.
\end{proof}

\section{Consequences and variants}\label{sec:consequences}

\subsection{Moduli and minimal resultants}
Fix a locally closed immersion \(\iota\) of the moduli space
\(\MM_d\) into projective space over \(\overline{\Q}\), and denote
the associated height by \(h_{\MM_d}\). Let \(\mathfrak R_f\) be
the minimal resultant ideal of \(f\). Its exponent at a finite place
\(v\) is the least valuation of the resultant of a primitive lift
among the \(\GG(K_v)\)-conjugates of \(f\). The bound below also
holds if one minimizes over \(\GG(K)\) at each \(v\).

\begin{corollary}\label{strong}
Under the input of Section~\ref{sec:input}, for every wandering
\(x\in\PL(K)\) and \([K:\Q]\le D\),
\[
 \hhat_f(x)\gg_{d,D,\iota}
 1+h_{\MM_d}([f])+
 \frac{\log\Norm_{K/\Q}\mathfrak R_f}{[K:\Q]} .
\]
\end{corollary}
\begin{proof}
The map from the open coefficient space of rational maps to the
embedded moduli space is a fixed morphism. On finitely many open charts
it is given by tuples of homogeneous polynomials of bounded degrees.
Choose \(g\) minimizing the coefficient height in the
\(\GG(K)\)-conjugacy class of \(f\). Evaluate the chart polynomials
at \(g\) in a finite extension of \(K\) containing their coefficients.
The absolute height inequality for polynomial evaluation gives
\(h_{\MM_d}([f])\ll_{d,\iota}1+h(g)\).
At each finite place the exponent of \(\mathfrak R_f\) is at most
\(r_v\) for this model over \(K\). The weighted sum in the proof of
Lemma~\ref{model} therefore gives
\[
 [K:\Q]^{-1}\log\Norm_{K/\Q}\mathfrak R_f
 \le 2d\,h(g)+\log((2d)!).
\]
The assertion follows from \eqref{lang}. Since \([K:\Q]\le D\),
the same lower bound holds with \(\log\Norm_{K/\Q}\mathfrak R_f\)
in place of the normalized term after dividing the implied constant
by \(D\).
\end{proof}

\subsection{Points of bounded degree}
Let \([K:\Q]\le D\), let \(f\in K(z)\) have degree \(d\ge2\), and
fix an integer \(r\ge1\). Put \(M'=M(d,Dr)\). Under the hypothesis
of Theorem~\ref{main},
\begin{equation}\label{degree}
 \#\{x\in\Pre(f,\overline K):[K(x):K]\le r\}
 \le \sum_{0\le i<j\le M'}(d^i+d^j).
\end{equation}
Indeed, for each such \(x\), the entire orbit lies in \(\PL(K(x))\) and
\([K(x):\Q]=[K(x):K][K:\Q]\le Dr\). By \eqref{ubc}, two of the first
\(M'+1\) iterates agree at \(x\). The equation \(f^i=f^j\) is cut out
on \(\PL\) by a nonzero form of degree \(d^i+d^j\), since the two maps
have different degrees. Taking the union proves \eqref{degree}.
For wandering \(x\) in the same degree range, Corollary~\ref{strong}
over \(K(x)\) gives
\(\hhat_f(x)\gg_{d,D,r,\iota}1+h_{\MM_d}([f])\).
In \eqref{lang} applied over \(K(x)\), the minimum defining
\(\HH_{K(x)}(f)\) is taken over \(\GG(K(x))\).

\subsection{A weaker higher \texorpdfstring{\(abc\)}{abc} hypothesis over a fixed field}

Fix a number field \(K\). Suppose that for arbitrarily large integers
\(l\) there is a bound
\[
 h([a])\le c_l\rad_K(a)+C_{K,l},\qquad c_l>0,
\]
for nonzero entries summing to zero in \(K^l\), outside a proper closed
subset of the projective sum-zero hyperplane. If \(c_l/l\to0\) along
these lengths, Theorem~\ref{main} holds over \(K\) with constants
depending on \(K,d\). In particular the fixed-field conjecture in
\cite[Conjecture 2.1]{Looper} suffices.

Take \(k=l-2\). Choose a homogeneous polynomial that vanishes on the
exceptional set but does not vanish identically on the zero-sum
hyperplane. As in the proof of Proposition~\ref{config}, the
parametrization \eqref{telescope} has Zariski dense image in that
hyperplane. The chosen polynomial therefore pulls back to a nonzero
polynomial \(Q\). The proof of Lemma~\ref{exception} applies to coefficients
in \(\overline{\Q}\) as well.
For \(T\subset\PL(K)\) with \(m=\#T\ge 3+\max\{1,4\deg Q\}\)
and any finite set \(B\) of finite places of \(K\), the estimates
\eqref{retained} and \eqref{radical} give
\[
 \rho(T)\le (4c_l/k)\wt_K(B)+24c_l\Col_{K,B}(T)+O_{K,l}(1).
\]
In the proof of Theorem~\ref{main} work directly over \(K\). First choose
one length making \(4c_l/k\) small enough to absorb the bad-prime term
using Lemma~\ref{model}. With that length fixed, decrease \(\delta\)
and increase the size threshold to absorb the collision term. Northcott's
theorem finishes the argument as before.

\subsection{Number fields of unbounded degree}\label{unbounded}
For the relative higher \(abc\) inequality we use the normalized
logarithmic discriminant
\[
 \mathfrak d_K=[K:\Q]^{-1}\log|\operatorname{disc}(K)|.
\]
\begin{proposition}\label{variable}
Assume the relative sharp higher \(abc\) statement of \cite{OAI}.
For each \(d\ge2\) there exist \(\delta_d>0\) and an integer \(M_d\)
such that for every \(u>0\) there is \(A_{d,u}>0\) with the following
property. For every number field \(K\) and every \(f\in K(z)\)
of degree \(d\), if
\[
 \HH_K(f)> A_{d,u}[K:\Q]^u(1+\mathfrak d_K),
\]
then \(\#\{x\in\PL(K):\hhat_f(x)\le\delta_d\HH_K(f)\}\le M_d\).
\end{proposition}
\begin{proof}
Take \(F=E=K\), \(b=1\) and \(\varepsilon=1\) in \cite{OAI}.
The coordinate ratios lie in the base field and the relative
ramification term vanishes. For \(a\in(K^\times)^{n+1}\) with
\(\sum_i a_i=0\) and \(P(a_1,\ldots,a_n)\ne0\), this gives
\[
 h([a])\le 2\rad_K(a)+C_{n,u}[K:\Q]^u(1+\mathfrak d_K).
\]
For these choices, \(P\) depends only on \(n\), since it is chosen
before \(u\) and \(K\). The proof of Proposition~\ref{config} gives
\[
 \rho(T)\le \frac{8}{k}\wt_K(B)
  +48\Col_{K,B}(T)+C'_{k,u}[K:\Q]^u(1+\mathfrak d_K)
\]
for \(m\ge m_0(k)\). The factor \([K:\Q]^u(1+\mathfrak d_K)\) is
at least \(1\), so the constant from Lemma~\ref{exception} is absorbed
in the last term. Apply this bound over \(K\) to a minimizing model
\(g\). Lemma~\ref{model} gives \(\wt_K(B_g)\ll_d H\), so the coefficient
of \(H/k\) in the analogue of \eqref{absorb} depends only on \(d\).
We may therefore choose \(k,\delta_d,m_1\) as in the proof of
Theorem~\ref{main}, depending only on \(d\).
For \(m\ge m_1\) absorption gives
\(H\le A_{d,u}[K:\Q]^u(1+\mathfrak d_K)\) for a suitable constant.
Under the strict hypothesis we therefore cannot choose \(m_1\)
distinct small points. Thus \(M_d=m_1-1\) works.
\end{proof}

\subsection*{Effectivity}
The bounds are qualitative because the argument uses only the
existence of the exceptional polynomial and the additive constant
in the higher \(abc\) inequality. In particular, it gives no explicit
maximum period for a rational point of a quadratic map over \(\Q\).

\medskip
\noindent\textit{AI disclosure.} GPT-6.3 Astra provided the proof
presented in this paper. The authors revised and formalized the proof.

\smallskip
\noindent\textit{Manuscript status.} The manuscript has not undergone
peer review.
\end{document}